\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{b1713955e1025ca517b7016a8971d3a3c7fccfdf3f749dd2d4eeb5d5f7925e57}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\card}[1]{\##1}
\newcommand{\iv}[2]{[#1,#2)}
\newcommand{\lcm}{\operatorname{lcm}}

\title{Residue tests of bounded modulus certify neither primes nor prime values of \texorpdfstring{$x^2+1$}{x\textasciicircum 2+1} or \texorpdfstring{$x^2+3$}{x\textasciicircum 2+3}}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Residue tests of bounded modulus and prime values}

\hypersetup{
  pdftitle={Residue tests of bounded modulus certify neither primes nor prime values of x\textasciicircum 2+1 or x\textasciicircum 2+3},
  pdfauthor={Yifeng Li},
  pdfsubject={A residue test of modulus B is a real function on the natural numbers built from constants by branching on residues, sums and real multiples, the moduli along every branch having least common multiple at most B. Such tests certify no prime on intervals [n, n+N) with n > 2B and N >= 8B\textasciicircum 3, and for large B no prime value of x\textasciicircum 2+1 there, nor of x\textasciicircum 2+1 or x\textasciicircum 2+3 when N >= 32B\textasciicircum 4. We determine the moduli a certificate must read and give weights in [0, 1+a] on composite values that reproduce all residue counts modulo 1, ..., B in four Landau-type problems. All statements are proved in Lean 4.},
  pdfkeywords={sieve methods, parity problem, Landau's problems, residue classes, certificates, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
A residue test of modulus $B$ is a real function on the natural numbers built from constants by
branching on residues, sums and real multiples, the moduli along every branch having least common
multiple at most $B$. Such tests certify no prime on intervals $\iv n{n+N}$ with
$n>2B$ and $N\ge8B^3$, and for large $B$ no prime value of $x^2+1$ there, nor of $x^2+1$ or $x^2+3$
when $N\ge32B^4$. We determine the moduli a certificate must read and give weights in $[0,1+a]$ on
composite values that reproduce all residue counts modulo $1,\dots,B$ in four Landau-type problems.
All statements are proved in Lean~4.
\end{abstract}


This note registers the four theorems of batch \texttt{B0101} of \cite{clarelab2026math}. They
concern what can be certified about primes by functions that see only residues modulo numbers up to
a bound $B$. Each theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

For $n,N\in\N$ we write $\iv n{n+N}=\{x\in\N : n\le x<n+N\}$. A \emph{property} is a predicate
$\Theta$ on $\N$.

\emph{Residue tests.} Let $B\in\N$. Let $(C_B(d))_{d\in\N}$ be the least family of sets of functions
$\N\to\R$ such that $C_B(d)$ contains every constant function when $1\le d\le B$; if $q\ge1$ and
$g_0,\dots,g_{q-1}\in C_B(\lcm(d,q))$, then the function $x\mapsto g_{x\bmod q}(x)$ lies in $C_B(d)$;
and every $C_B(d)$ is closed under sums and real multiples. A \emph{residue test of modulus $B$} is
an element of $C_B(1)$.

\emph{Certificates.} A \emph{certificate of modulus $B$ for $\Theta$ on $\iv n{n+N}$} is a residue
test $f$ of modulus $B$ with $f(x)\le0$ for every $x\in\iv n{n+N}$ at which $\Theta$ fails and
$\sum_{x\in\iv n{n+N}}f(x)>0$. A function $f\colon\N\to\R$ \emph{reads only} a set $T\subseteq\N$ if
$f(x)=f(y)$ for all $x,y\in\N$ with $x\equiv y\pmod q$ for every $q\in T$.

\emph{Reproducing weights.} For a finite set $S\subseteq\N$, a function $w\colon S\to\R$
\emph{reproduces the residue counts of $S$ modulo $1,\dots,B$} if for all $1\le q\le B$ and $r\in\N$
\[
  \sum_{x\in S,\ x\equiv r\ (\mathrm{mod}\ q)}w(x)=\card\{x\in S : x\equiv r\pmod q\}.
\]

\begin{theorem}[Positive weights on $4B^2-1$ terms of an arithmetic progression reproduce the residue counts modulo $1,\dots,B$ of an interval]\label{thm:progression}
Let $B\ge1$, let $P\in\N$ be coprime to every $q$ with $1\le q\le B$, and let $N\ge4B^3$ and
$n,a\in\N$. There are reals $c_0,\dots,c_{4B^2-2}$ with $N/(12B^4)\le c_k\le5N/(6B^2)$ for all $k$
such that for all $1\le q\le B$ and $r\in\N$
\[
  \sum_{k<4B^2-1,\ a+Pk\equiv r\ (\mathrm{mod}\ q)}c_k=\card\{x\in\iv n{n+N} : x\equiv r\pmod q\}.
\]
\end{theorem}

\begin{theorem}[Moduli that certificates by residue tests of bounded modulus must read]\label{thm:moduli}
\leavevmode
\begin{enumerate}
\item Let $B\ge1$, let $P\ge1$ be coprime to every $q$ with $1\le q\le B$, let $N\ge4B^2P$ and
  $n,r\in\N$, and let $\Theta$ fail at every $x\in\iv n{n+N}$ with $x\equiv r\pmod P$. Then there
  is no certificate of modulus $B$ for $\Theta$ on $\iv n{n+N}$.
\item Let $B\ge1$, $N\ge4B^3$, $n\in\N$, $T\subseteq\{1,\dots,B\}$, let $\Theta$ be a property and
  $f$ a certificate of modulus $B$ for $\Theta$ on $\iv n{n+N}$ that reads only $T$. If $p$ is a
  prime with $4B^2p\le N$ and $\Theta$ fails at every $x\in\iv n{n+N}$ of some residue class
  modulo $p$, then $p$ divides some element of $T$.
\item Let $B$, $N$, $n$, $T$, $\Theta$ and $f$ be as in (b), and let $S$ be a finite set of primes
  such that $4B^2p\le N$ for every $p\in S$, $\Theta$ fails at every $x\in\iv n{n+N}$ of some
  residue class modulo $p$ for every $p\in S$, and $pp'>B$ for all distinct $p,p'\in S$. Then
  $\card S\le\card T$.
\item Let $B\ge1$, $N\ge4B^3$, $n\in\N$, $T\subseteq\{1,\dots,B\}$ and $F\colon\N\to\N$, and let
  $S$ be a finite set of primes $p\le B$ with $\sum_{p\in S}1/p\le1/12$ such that for every
  $p\in S$: $p\mid F(x)$ if and only if $p\mid F(y)$, for all $x\equiv y\pmod p$; there is $r\in\N$
  with $p\mid F(x)$ for every $x\in\iv n{n+N}$ with $x\equiv r\pmod p$; and
  $\card\{x\in\iv n{n+N} : p\mid F(x)\}\le6N/p$. Then every $p\in S$ divides some element of $T$
  if and only if there is a certificate of modulus $B$ on $\iv n{n+N}$ that reads only $T$ for the
  property that no $p\in S$ divides $F(x)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Residue tests of modulus $B$ certify neither primes nor prime values of $x^2+1$ or $x^2+3$ in intervals of length polynomial in $B$]\label{thm:landau}
\leavevmode
\begin{enumerate}
\item For all $B\ge1$, $n>2B$ and $N\ge8B^3$ there is no certificate of modulus $B$ for the
  property that $x$ is prime on $\iv n{n+N}$.
\item There is $B_0$ such that for all $B\ge B_0$, $n>2B$ and $N\ge8B^3$ there is no certificate of
  modulus $B$ on $\iv n{n+N}$ for the property that $x^2+1$ is prime, and if moreover $N\ge32B^4$,
  there is none for the property that $x^2+1$ is prime or $x^2+3$ is prime.
\end{enumerate}
\end{theorem}

For $z,x\in\N$ let $\rho_z(x)\colon\N\to\N\cup\{\bot\}$ send a prime $p\le z$ dividing
$(x^2+1)(x^2+3)$ to $x\bmod p$ and every other natural number to $\bot$. For $a>0$, a finite set
$S\subseteq\N$ \emph{carries weights for} a property $\Pi$ if some $w\colon S\to[0,1+a]$ reproduces
the residue counts of $S$ modulo $1,\dots,B$ and $\Pi(x)$ holds at every $x\in S$ with
$w(x)\neq0$.

\begin{theorem}[{Weights in $[0,1+a]$ on composite values reproduce residue counts modulo $1,\dots,B$ in four Landau-type problems}]\label{thm:weights}
Let $0<a\le1$ be real and $d\in\N$ with $d\ge128/a^2$, and put
$E_B=2+200d(\lfloor\log_2B\rfloor+1)$. There is $B_0$ such that for every $B\ge B_0$ the following
hold.
\begin{enumerate}
\item For every $N\ge B^{E_B}$: the set $\{x\in\N : N^2<x<(N+1)^2\}$ carries weights for the
  property that $x$ is not prime; $\iv N{2N}$ carries weights for the property that neither $x^2+1$
  nor $x^2+3$ is prime; for every $k\in\N$, $\iv N{2N}$ carries weights for the property that neither
  $x$ nor $x+k$ is prime; and for every $M\ge3N$, $\iv N{2N}$ carries weights for the property that
  neither $x$ nor $M-x$ is prime.
\item For all $n,N,z\in\N$ with $z\le B$, $N\ge B^{E_B}$ and $n>B^{2d}$ there is
  $w\colon\iv n{n+N}\to[0,1+a]$ such that for every $x\in\iv n{n+N}$ with $w(x)\neq0$ the numbers
  $x^2+1$ and $x^2+3$ are not both prime, and neither is prime if moreover $\rho_z(x)(p)=\bot$ for
  every $p$; and for every family $(f_\beta)$ of residue tests of modulus $B$ indexed by the
  functions $\beta\colon\N\to\N\cup\{\bot\}$,
  \[
    \sum_{x\in\iv n{n+N}}w(x)\,f_{\rho_z(x)}(x)=\sum_{x\in\iv n{n+N}}f_{\rho_z(x)}(x).
  \]
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

Ford and Maynard \cite[p.~2]{FMSieves} record Selberg's example $a_n=1+\lambda(n)$, with $\lambda$
the Liouville function, for which $a_n-1$ satisfies their Type~I estimate for every $\gamma<1$ and
$\sum_pa_p=0$, and \cite[Theorem~2.1, p.~3]{FMSieves} gives, for every Type~I range $[0,1-\gamma]$ and
Type~II range $[\theta,\theta+\nu]$ with $(\gamma,\theta,\nu)$ as in their condition~(1.1) and
$\nu\le\nu_0(\gamma)$, for every sufficiently large $x$, a bounded
non-negative sequence $(a_n)_{x/2<n\le x}$ such that $a_n-1$ satisfies their Type~I and Type~II
estimates and $a_p=0$ for all primes $p$. New are, with explicit lengths, the weights on
progressions of \cref{thm:progression} and the weights bounded by $1+a$ on composite values of
\cref{thm:weights}, which reproduce exactly the count of every residue class modulo every $q\le B$,
and, for residue tests of modulus $B$, the moduli a certificate must read in \cref{thm:moduli} and
the absence of certificates in \cref{thm:landau}.

Landau listed four basic problems about primes at the 1912 Cambridge congress: primes of the form
$n^2+1$, the binary Goldbach conjecture, the twin prime conjecture and a prime between neighbouring
squares \cite[Abstract, p.~357]{PintzLandau}. The four sets of \cref{thm:weights}(a) carry weights
for the corresponding composite properties, with $x^2+1$ and $x^2+3$ in place of $n^2+1$, every
shift $k$ and every $M\ge3N$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0101} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0101}{\texttt{\rev}}. The file
\path{batches/B0101/B0101/Statements/Main.lean} defines residue tests as
\texttt{B0101.ResidueTest}, certificates as \texttt{B0101.IsCertificate}, reading only a set as
\texttt{B0101.DependsOnlyOnResidues}, reproduction as \texttt{B0101.Reproduces}, weights carried by a
set as \texttt{B0101.BoundedReproducingWeights} and $\rho_z$ as \texttt{B0101.smallPrimeResidues},
and the statements of \cref{thm:progression,thm:moduli,thm:landau,thm:weights} as the propositions
\texttt{B0101.Statements.ProgressionReproduction}, \texttt{B0101.Statements.CertificateModuli},
\texttt{B0101.Statements.LandauProblems} and
\texttt{B0101.Statements.CompositeReproducingWeights}. The file
\path{batches/B0101/B0101/Verify.lean} proves them as the theorems \texttt{B0101.R0234},
\texttt{B0101.R0235}, \texttt{B0101.R0236} and \texttt{B0101.R0237} and prints their axioms.
Each of the four theorems depends on the axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} only.
The batch is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}